\documentclass[printscheme]{aomart}
\usepackage{amsmath,amssymb}
\hypersetup{hidelinks}

\fancypagestyle{firstpage}{%
  \fancyhf{}\chead{\scriptsize Research manuscript, December 21, 2026}%
  \cfoot{\footnotesize\thepage}}
\doinumber{}
\copyrightnote{}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\TT}{\mathbb T}
\newcommand{\Len}{\operatorname{len}}
\newcommand{\nrank}{\operatorname{dim}_{\mathrm N}}
\newcommand{\ars}{\operatorname{arsinh}}
\newcommand{\EEa}{\mathbb E}
\newcommand{\HHt}{\mathcal H}
\newcommand{\dx}{\,d\mu}
\newcommand{\cm}{\lambda}
\newcommand{\Rho}{\rho}

\title[The first limit point of nonreciprocal Mahler measures]
  {The first limit point of Mahler measures of nonreciprocal irreducibles}
\author[Z. Wang]{Zi Wang}
\address{Peking University}
\email{1445734307wz@gmail.com}
\date{}

\begin{document}
\begin{abstract}
We give a proof of the irreducible form of Boyd's first-limit-point
conjecture. The least accumulation point of the Mahler measures of
nonreciprocal irreducible integer polynomials is \(M(1+x+y)\).
A bound for the coefficient length of a sparse quotient gives a fixed
Laurent polynomial along a convergent subsequence. The theorem of
Bombieri, Masser and Zannier controls the common factors introduced by
specialization. A sharp lower bound in Newton dimension at least two
then follows from the first two nonzero layers of a quotient and a
two-coefficient Schwarz--Pick inequality. An irreducible trinomial
sequence attains the limit.
\end{abstract}
\maketitle

\section{Introduction}
Let \(\TT\) denote the unit circle, with probability Haar measure. For a
nonzero integral Laurent polynomial \(P\) in \(s\) variables put
\[
  m(P)=\int_{\TT^s}\log|P|\dx,\qquad M(P)=\exp m(P).
\]
The integral is finite and \(m(P)\ge 0\) by iterated Jensen's formula.
Set \(\cm=m(1+x+y)\) and \(\Rho=\exp\cm\).
The measure is multiplicative in its exponential form. Units of the
integral Laurent ring are signed monomials. We write \(P^*(z)=P(z^{-1})\)
and use \(\nrank P\) for the affine dimension of its support.

For \(P\in\Z[z]\) of degree \(d\) with \(P(0)\ne0\), write
\(P^{\mathrm{rev}}=z^d P^*\). Let
\[
 \mathcal S=
 \bigl\{M(P):P\in\Z[z]\text{ irreducible},\ P(0)\ne0,\
                       P^{\mathrm{rev}}\ne P,\ P^{\mathrm{rev}}\ne-P\bigr\}.
\]
\begin{theorem}\label{th:limit}
The derived set \(\mathcal S'\) has least element \(M(1+x+y)\).
\end{theorem}

Boyd identified \(M(1+x+y)=1.38135644\ldots\) as a candidate for the
first accumulation point of the nonreciprocal Mahler spectrum
\cite[Section 4]{Boyd}. Voutier treats the comparison with this
value for nonreciprocal trinomials of height one \cite{Voutier}.

The lower bound follows from a reduction to a Laurent polynomial of
Newton dimension at least two and the following estimate.

\begin{proposition}\label{th:min}
Let \(P\) be a nonzero integral Laurent polynomial coprime to its
reciprocal in the integral Laurent ring. If \(\nrank P\ge2\), then
\(M(P)\ge\Rho\).
\end{proposition}

For irreducible \(P\) in the definition of \(\mathcal S\), passing to
Laurent polynomials gives \(\gcd(P,P^*)=1\), where gcds in Laurent
rings are taken up to units. If arbitrary reciprocal factors are
allowed, a fixed nonreciprocal factor of measure below \(\Rho\) can
be multiplied by reciprocal factors with measures tending to one
whenever such factors exist.

\section{Sparse quotients}\label{sec:sparse}
Use probability Haar measure on $\TT^s$ and write
\[
    \Len(P)=\sum_\nu|P_\nu|,\quad
    m(P)=\int\log|P|,\qquad
    \HHt(P,Q)=\int\log\max(|P|,|Q|).
\]
All polynomials here are nonzero Laurent polynomials over $\Z$ unless otherwise stated. Bounds are uniform in $s$. The length counts the coefficients with their absolute values.

\begin{theorem}\label{th:sparse}
For each $H<\infty$ there is a finite $C(H)$ such that
\begin{equation}\label{eq:repr}
             \HHt(P,Q)\le H
        \ \Longrightarrow\
            P/Q=A/B,\quad \Len(A)+\Len(B)\le C(H).
\end{equation}
The polynomials $A,B$ are integral, with arbitrary exponents. In particular a common polynomial factor may be needed to obtain the short representation from a reduced quotient. Conversely the reduced integral representatives of a quotient of length at most $C$ have $\HHt\le\log C$.
\end{theorem}

For the converse, remove the common factor of the short representatives, using additivity of $\HHt$ under common multiplication by a polynomial and nonnegativity of $m$ on integral polynomials. We do not assert a coefficient bound for the reduced pair itself. The polynomial $(1-z^n)/(1-z)$ illustrates this distinction.

\subsection{A discrete separation lemma}
For this section let $\Gamma$ be a countable abelian group. Convolution is written additively. Denote by $\Z[\Gamma]$ the finitely supported integral functions.

\begin{lemma}\label{le:entropy}
Let $f,g\in\ell^2(\Gamma;\R)$ with $\|f\|_2^2+\|g\|_2^2\le K$, $K\ge1$. Assume that for every $A,B\in\Z[\Gamma]$ the sequence $A*f+B*g$ is zero or has supremum norm at least one. Then
\[
     A*f+B*g=0
\]
for some $A,B$ not both zero with $\|A\|_1+\|B\|_1\le C_0(K)$.
\end{lemma}
\begin{proof}
We use the entropy of rounded integer convolutions.

\paragraph{A rounding estimate.}
All entropies use natural logarithms. Let $Z=\sum_i a_i X_i$ be a finite linear combination of independent centered real variables with $|X_i|\le M$. Put $v=M^2\sum_i a_i^2$ and $Y=\lfloor 2Z+1/2\rfloor$. Then
\begin{equation}\label{eq:round}
        \mathrm{Ent}(Y)\le \log(20(1+\sqrt v)),\qquad
        \mathrm{Ent}(Y)\le 10^5\min(v,v^2).
\end{equation}
Indeed $\EEa Y^2\le 8v+1/2$. Add an independent uniform random variable on $[-1/2,1/2]$, whose sum with $Y$ has differential entropy $\mathrm{Ent}(Y)$, and use the Gaussian upper bound at fixed variance. This gives the first estimate. The exponential moment bound for independent centered bounded variables gives
$\Pr(|Y|\ge k)\le2\exp(-k^2/(32v))$ for $k\ge1$, since this event requires $|Z|\ge k/4$. Use $-t\log t\le\sqrt{t}$ for nonzero outcomes, and $-t\log t\le1-t$ for the zero outcome. The resulting sum is at most $6\sum_{k\ge1}\exp(-k^2/(64v))$. Applying $\exp(-u)\le u^{-1}$ and $\exp(-u)\le u^{-2}$ gives the last estimate. The case $v=0$ is immediate.

\paragraph{Choice of scales.}
Let $M=\lceil10^6 K^2\rceil$ and start with $k_0=1$. For positive integers $k$ set
\[
        U(k)=(101(k+1)^2)^k,\qquad
        k_{j+1}=\lceil10^9 M^4 K^2 U(k_j)\rceil,\qquad
        J=\lceil10^8 M^2 K\rceil+1.
\]
Order the locations in nonincreasing order of $a(x)=|f(x)|^2+|g(x)|^2$, padding by zero when necessary. For a finite group just use the available locations. Since $\sum a(x)\le K$, some $j<J$ has total mass between ranks $k_j+1$ and $k_{j+1}$ at most $10^{-8}/M^2$. Split both sequences into three parts, on the first $k=k_j$ locations, on this intermediate range, and on the remaining locations. Denote these sets by $T_0,T_1,T_2$. On $T_2$ every $a(x)$ is at most $K/k_{j+1}$.

There is a nonempty finite $I\subset\Gamma$ of size $n\le U(k)$ with $|I+T_0|\le(6/5)n$. In fact let $I_b$ consist of sums of at most $b$ elements of $T_0$, allowing the empty sum. We have $|I_b|\le(b+1)^k$ by commutativity. For some $b<100(k+1)^2$ the growth from $I_b$ to $I_{b+1}$ is at most $6/5$, since $(6/5)^{100(k+1)^2}>(101(k+1)^2)^k$. Take $I=I_b$.

\paragraph{The entropy comparison.}
Choose all coefficients of $A,B$ on $I$ independently and uniformly from the integers in $[-M,M]$ and put them zero elsewhere. The input entropy is $2n\log(2M+1)$. For the output $Z=A*f+B*g$ round each coordinate as in \eqref{eq:round}, writing the resulting sequence as $Y$. The variance parameter at $x$ is
\[
                  v(x)=M^2\sum_{i\in I}a(x-i).
\]
On $I+T_0$ use $v(x)\le M^2 K$, so the sum of the marginal entropies there is at most
\[
                         \tfrac65 n\log(20(1+M\sqrt K)).
\]
At every other location write $v=v_1+v_2$ using $T_1,T_2$. We have
\[
 \begin{gathered}
     \sum v_1\le10^{-8}n,\qquad \sum v_2\le M^2 n K,\\
     \sup v_2\le M^2 n K/k_{j+1}\le10^{-9}/(M^2 K).
 \end{gathered}
\]
The intermediate part uses only its small total mass. For the remaining part the very small pointwise variance is essential. On coordinates with $v_1\ge v_2$ bound the entropy by $2\cdot10^5 v_1$, and elsewhere by $4\cdot10^5 v_2^2$. Their sum is below $0.01 n$.

All inputs range over a finite set and each rounded output has finite support since the original output belongs to $\ell^2$. Hence ordinary finite entropy subadditivity applies. We conclude
\[
      \mathrm{Ent}(Y)\le
         \tfrac65 n\log(20(1+M\sqrt K))+0.01 n < 2n\log(2M+1).
\]
For the strict inequality use $1+M\sqrt K\le2M\sqrt K$ and $\log M\ge6\log10+2\log K$. Two distinct inputs have identical rounded output. The difference of their original outputs has all coordinates of modulus at most $1/2$, hence is zero by hypothesis. Their input difference proves Lemma~\ref{le:entropy} with, for instance,
\[
                           C_0(K)=4M U(k_J).
\]
This bound is very large. Its role is to keep the argument independent of the group and the locations of its coefficients. 
\end{proof}
\subsection{Proof of the sparse-quotient theorem}

\begin{proof}[Proof of Theorem~\ref{th:sparse}]
Use $\Gamma=\Z^s$ and fix an additive total order, for instance the lexicographic order. We first construct a multiplier $h$ with real Fourier coefficients, supported at nonnegative indices for this order, with constant coefficient one, such that
\begin{equation}\label{eq:bound}
                  \|Ph\|_2^2+\|Qh\|_2^2\le 2e^{2H+2}.
\end{equation}
Choose $\epsilon>0$ so that $u=\log\max(\epsilon,|P|,|Q|)$ has mean $u_0\le H+1$. This is possible by integrability of the log modulus of a nonzero polynomial. The function $u$ is real and invariant under simultaneous complex conjugation of the variables, so its Fourier coefficients are real. Take real even trigonometric approximations $u_j$ converging uniformly to $u$ with the same mean, by product Fej\'er sums. Put
\[
                   h_j=\exp\left(-2\sum_{\nu>0}\widehat u_j(\nu)z^\nu\right).
\]
Every nonconstant term in the expansion has strictly positive index, since the order is additive. In particular the constant coefficient is one. Also $|h_j|=\exp(u_0-u_j)$ and the $h_j$ are bounded in $L^2$. Take a weak limit $h$ along a subsequence. It retains the coefficient conditions, and weak lower semicontinuity gives \eqref{eq:bound} by uniform convergence of the moduli.

Apply Lemma~\ref{le:entropy} to the Fourier coefficients of $Ph,Qh$. For integral $A,B$ the least index of $AP+BQ$, if nonzero, retains its nonzero integer coefficient upon multiplication by $h$. This proves separation even in several variables; no well-ordering of the entire group is required. A relation now gives $AP+BQ=0$ with both polynomials nonzero and with sum of lengths at most $C_0(2e^{2H+2})$. Rearrange and rename the polynomials to obtain \eqref{eq:repr}.
\end{proof}

\section{The specialization reduction}\label{sec:specialization}

For a free abelian group \(L\) of finite rank write \(z^v\) for
the monomial with exponent \(v\in L\). An integral linear map
\(\psi:L\to\Z^s\) induces a substitution \(F\mapsto [F]_\psi\).
We say that a sequence of maps has no bounded relations if every
fixed nonzero \(v\in L\) satisfies \(\psi_i(v)\ne0\) for all large
\(i\). Equivalently, the shortest nonzero vector in the kernel tends
to infinity in any fixed lattice norm. The Boyd--Lawton theorem in
its matrix form then gives
\[
                  m([F]_{\psi_i})\longrightarrow m(F)
\]
for each fixed nonzero Laurent polynomial \(F\)
\cite[Theorem 3.1]{BGMP}. This is used below also for Laurent
polynomials with complex coefficients.

\begin{lemma}\label{lem:specialization}
Suppose \(U,V\in\Z[L]\) are nonzero and coprime. If
\(\psi_i:L\to\Z\) have no bounded relations, then for all large \(i\)
the gcd of \([U]_{\psi_i}\) and \([V]_{\psi_i}\) has measure one.
\end{lemma}

\begin{proof}
Fix a basis of \(L\) and write \(\psi_i(v)=a_i\cdot v\).
Clearing monomial factors gives coprime ordinary polynomials
over \(\Q\). By the theorem of Bombieri, Masser and Zannier
\cite[Theorem 2.2]{ASZ}, a common zero of the two specializations
at a nonzero \(\xi\) which is not a root of unity forces
\(a_i\cdot b=0\) for a nonzero integer vector \(b\) whose norm is
bounded in terms of \(U,V\). There are only finitely many such
vectors. Thus for all large \(i\), every common nonzero root
is a root of unity. The supports of \(U\) and \(V\) are eventually
separated under the maps, so their coefficient contents do not
change. The gcd has content one because the original pair is
coprime over \(\Z\). Up to a Laurent unit the gcd is therefore a
product of cyclotomic polynomials.
\end{proof}

\begin{proposition}\label{prop:reduction}
Suppose \(P_i\) are one-variable integral Laurent polynomials
coprime to \(P_i^*\), and \(M(P_i)\) are distinct and converge to
a finite limit. There is a Laurent polynomial \(U\) with
\(\gcd(U,U^*)=1\) and \(\nrank U\ge2\) such that
\[
                        \lim_i M(P_i)=M(U).
\]
If each \(P_i\) is irreducible, \(U\) is irreducible as well.
\end{proposition}

\begin{proof}
Since \(|P_i|=|P_i^*|\) on the circle,
\(\HHt(P_i,P_i^*)=m(P_i)\). Apply
Theorem~\ref{th:sparse} to write
\[
               P_i/P_i^*=A_i/B_i,\qquad
               \Len(A_i)+\Len(B_i)\le K
\]
with \(K\) independent of \(i\). Pass to a subsequence with
fixed lists of nonzero integer coefficients for \(A_i\) and \(B_i\).
Use one basis vector per term in the two lists. This gives two
fixed linear forms on a lattice \(\Z^a\), with \(A_i,B_i\) their
substitutions under maps \(\Z^a\to\Z\).

Pass to a diagonal subsequence on which the image of each fixed
vector is either eventually zero or eventually nonzero. The
vectors with eventually zero image form a saturated sublattice
\(L_0\). After discarding finitely many terms the maps kill a
basis of \(L_0\) and factor through \(L=\Z^a/L_0\), a free
abelian group. The induced maps \(\psi_i:L\to\Z\) have no
bounded relations.

Project the two forms onto \(L\) and remove their gcd there to get
coprime \(U,V\in\Z[L]\). The removed factor has nonzero image
since both \(A_i\) and \(B_i\) are nonzero. In \(\Z[L]\) one has
\[
                             UU^*=VV^* .
\]
Indeed the identity holds after each remaining substitution
by the quotient identity, and finitely many distinct exponents
are eventually separated. Coprimality gives \(U\mid V^*\) and
\(V^*\mid U\). Thus \(V\) is associated to \(U^*\), and \(U\)
is coprime to its reciprocal.

The two specialized forms have quotient \(P_i/P_i^*\). Since
that quotient is reduced, unique factorization gives
\([U]_{\psi_i}=C_iP_i\), where \(C_i\) is a gcd of
\([U]_{\psi_i}\) and \([V]_{\psi_i}\) up to a unit. By
Lemma~\ref{lem:specialization}, \(M(C_i)=1\) for all late \(i\).
Boyd--Lawton now yields \(M(P_i)\to M(U)\).

If \(\nrank U=0\), \(U\) is a constant times a monomial, so
all late values are the same. If \(\nrank U=1\), translate the
support to contain zero and write all support exponents as
multiples of a fixed primitive vector \(v\in L\). For all late
\(i\), \(\psi_i(v)\ne0\). Substitution then pulls back Haar
measure under the map \(z\mapsto z^{\psi_i(v)}\). Hence
\(M(P_i)=M(U)\) for all late \(i\), again contradicting distinctness.

Finally, every nonunit factor of \(U\) has measure greater than
one. Indeed the multivariate Kronecker theorem
\cite{BoydKronecker} ensures that a nonunit factor of measure
one has a reciprocal extended cyclotomic factor, contrary to
\(\gcd(U,U^*)=1\). Boyd--Lawton implies that each such nonunit
factor still has measure greater than one under all sufficiently
late substitutions. If \(U\) had two nonunit factors, their
images would both have to contain \(P_i\) when \(P_i\) is
irreducible. This contradicts \([U]_{\psi_i}=C_iP_i\) and
\(M(C_i)=1\).
\end{proof}

\section{A direction for the multivariate bound}\label{sec:direction}
We may assume $m(P)\le\cm$. Every vertex coefficient of $P$ is $\pm1$: iterated Jensen, or Jensen in a monomial coordinate exposing that vertex, bounds its log modulus by $m(P)<\log2$. Work in the lattice spanned rationally by the support differences, taking its saturation and translating the support into it. This is a direct summand, so both coprimality and measure are preserved. Denote its rank by $r=\nrank P\ge2$.

For a nonzero real weight $w$ let $P_w$ be the polynomial on the face minimizing $w$ and $h_w(P)$ its minimum weight. Call the weight matched when
\begin{equation}\label{eq:match}
                 P_w=(L P^*)_w
\end{equation}
for a signed monomial $L$. The monomial is unique since the sets are finite and nonempty. At such a weight set
\[
   J(w)=h_w(P-LP^*)-h_w(P)>0,\qquad
   D_w=(P-LP^*)_w/P_w ,
\]
where the numerator is taken on the first surviving face of the difference. The difference never vanishes identically by coprimality. At all other weights set $J(w)=0$.

\begin{lemma}\label{le:geo}
At least one of the following occurs.
\begin{enumerate}
\item A matched primitive integral weight has $D_w$ not a scalar multiple of a monomial.
\item There exist a primitive integral weight $w$ and a signed monomial $L$ such that $A=P_w$ and $B=(LP^*)_w$ have the same minimum weight, the same Newton polytope and identical coefficients at all its vertices, but $A\ne B$.
\end{enumerate}
\end{lemma}
\begin{proof}
Generic weights are matched since their two faces are single vertices. The matched set is open. Near a matched weight the two exposed faces refine the original ones, so the same $L$ works. The function $J$ is continuous there, being a difference of two minima. It is also continuous at unmatched weights: along any approaching sequence of matched weights, pass to a subsequence with fixed $L$, possible since the shifts are differences of support exponents. At the limit the two initial weights agree. If the difference still started strictly later then the weight would be matched.

Suppose the first alternative fails. The subdivisions specifying the finite face data are rational polyhedral cones, so at every matched real weight $D_w$ is a scalar times a monomial. Consequently $J$ is locally linear at every such weight. Indeed the two faces of $P-LP^*$ and $P$ differ by a translation there, and the nearby minima occur within these same two faces. On a connected component of the matched set we thus have $J(w)=w\cdot n$ for a fixed nonzero integral vector $n$. The component is the entire open half-space $w\cdot n>0$, since it is open and relatively closed there by continuity and local connectedness of the matched set. Opposite weights have the same $L$ by inversion in \eqref{eq:match}. Thus the other open half-space is also a component with the same $L$. No nonzero weight on their separating hyperplane can be matched by continuity.

Choose any primitive integral $w$ on that hyperplane, possible since $r\ge2$. Perturbing $w$ to nearby generic weights in the two half-spaces shows that the faces $P_w$ and $(LP^*)_w$ have the same minimum weight and the same vertices with identical coefficients. In detail, each vertex can be exposed by an arbitrarily small generic perturbation, and the two resulting singleton faces coincide. The two original faces differ as $w$ was unmatched. This is the second alternative.
\end{proof}

In either alternative choose monomial coordinates $t,Y$ so that the $t$ exponent is the weight. Apply a common shift to get polynomials in $t$,
\begin{equation}\label{eq:polys}
      F(t,Y)=\sum_{i\ge0}F_i(Y)t^i,\qquad
      G(t,Y)=\sum_{i\ge0}G_i(Y)t^i ,
\end{equation}
from $P$ and $LP^*$ respectively. Their constant coefficients are nonzero, and $|F|=|G|$ on the torus. Put $\ell(Y)=\int_{\TT}\log|F(t,Y)|\dx(t)$, so $\int\ell=m(P)$.

\subsection{The common analytic multiplier on each fiber}
For almost every $Y$, there is an analytic function $h$ on the open unit disk, with $h(0)=1$, such that
\[
                         \|hF\|_\infty,\ \|hG\|_\infty\le e^\ell .
\]
To see this, replace the factors of $F$ having roots in the open disk by their reflected factors of identical boundary modulus. The resulting polynomial $W$ has no zeros inside and $|W(0)|=e^\ell$. Take $h=W(0)/W$. Any boundary zeros are shared with the same multiplicities by equality of the moduli. This also proves the bound for $hG$. We use the following coefficient form of Schwarz--Pick: if $\|f\|_\infty\le H$ and $k\ge1$, then
\begin{equation}\label{eq:Wiener}
                |f_k|\le H-|f_0|^2/H.
\end{equation}
Indeed take the average over rotations by the $k$-th roots of unity and apply Schwarz--Pick in the variable $t^k$.

\subsection{Excluding the second alternative}
Write $A=F_0,B=G_0$ in this case. If $|A|\not\equiv|B|$, set $H=\int\log\max(|A|,|B|)\le m(P)$ by the two Jensen inequalities. For the nonzero integral polynomial $AA^*-BB^*$, Jensen applied to $\log(1-e^{-2x})$ yields
\[
   0\le m(AA^*-BB^*)\le
        2H+\log\big(1-e^{-4H+2m(A)+2m(B)}\big).
\]
Thus $e^{2(m(A)+m(B))}\le e^{4H}-e^{2H}$, so $m(A)+m(B)<0.28$ by $\cm<0.323067$ and the estimates in Appendix~\ref{se:bounds}. Smyth's bound \cite{Smyth} implies that both are reciprocal up to units. Its multivariate form follows by a generic univariate substitution and Boyd--Lawton: the unequal supports or coefficients witnessing nonreciprocity persist when the finite set of pair sums is separated. The multiplicative bound applies after factoring out any reciprocal factors. The logarithmic bound is at least $\log(1.3247)>0.28$.

The centers of reflection for $A,B$ agree by equality of the polytopes. The signs also agree by equality of the vertex coefficients. Thus the two complex values lie on a common real line through zero at every torus point. It follows that
\[
        \max(|A|,|B|)=\tfrac12(|A+B|+|A-B|).
\]
A vertex coefficient of $A+B$ has modulus two and $A-B$ is nonzero. Convexity of the logarithm of a sum of exponentials gives $H\ge \log((2+1)/2)>\cm$, a contradiction.

If $|A|\equiv|B|$, at least one of $A,B$ is nonreciprocal. Otherwise their identical reflection units and $AA^*=BB^*$ would imply $A=\pm B$, which is excluded. Hence $H=m(A)=m(B)>0.28$. There is a first $j\ge1$ with $T=B F_j-A G_j\ne0$, since otherwise $F/G$ depends only on $Y$. This is impossible for coprime $F,G$ of positive $t$ width. The first coefficient at $j$ is preserved upon multiplication of $BF-AG$ by $h$. By \eqref{eq:Wiener},
\[
                  |T|\le 2e^\ell|A|\big(1-e^{-2(\ell-\log|A|)}\big).
\]
Integrate the logarithm, using $m(T)\ge0$ and concavity as above. This gives
\[
     1\le 2e^{m(P)+H}\big(1-e^{-2(m(P)-H)}\big)
             \le 4 e^{2\cm}(\cm-0.28)<1 .
\]
This excludes the second alternative.

\section{The first unequal layer}
In the first alternative $F_0=G_0=A$ and $j\ge1$ is least with $F_j\ne G_j$. Define
\[
             d=(F_j-G_j)/A,\qquad m=\ell-\log|A|,\qquad
             x=\ars(|d|/4),\qquad u=m-x .
\]
Here $m,x,u$ are functions of $Y$. The notation $m(P)$ always refers to the integrated logarithmic measure. In these coordinates $D_w=t^j d$, so $d$ is not a scalar times a monomial. Apart from null sets all these functions are defined and $d\ne0$.

Normalize the analytic functions of the previous section by setting $f=hF/A$, $g=hG/A$. Then $f_0=g_0=1$, their sup norms are at most $M=e^m$, and $f/g=F/G$ has formal expansion
\[
                   f/g=1+d t^j+\cdots .
\]
Applying \eqref{eq:Wiener} to $f_j-g_j=d$ gives $|d|\le4\sinh m$. In particular $u\ge0$ and
\begin{equation}\label{eq:cost}
                   m(P)=m(A)+\int x+\int u .
\end{equation}

\begin{lemma}\label{le:three}
Let $A,D$ be nonzero integral Laurent polynomials and suppose every vertex coefficient of $A$ is $\pm1$. If $D/A$ is not a scalar times a monomial and
\begin{equation}\label{eq:three}
                m(A)+\int\ars(|D/A|/4)<0.325,
\end{equation}
then $D/A$ is the sum of two distinct signed monomials.
\end{lemma}
\begin{proof}
First work in one variable $z$. After shifting $A,D$ separately, and changing signs if necessary, suppose $A(0)=1,D(0)\ge1$. Expand $R=D/A$ as an integral power series. For $\tau>0$ let
\[
                     E(\tau)=\exp\int\log(|A|^2+\tau|D|^2).
\]
We have
\begin{equation}\label{eq:varform}
          E(\tau)=\inf_{h(0)=1}\big(\|hA\|_2^2+\tau\|hD\|_2^2\big)
\end{equation}
over bounded analytic multipliers on the disk. The lower bound follows by Jensen. For the upper bound majorize $\frac12\log(|A|^2+\tau|D|^2)$ by a real trigonometric polynomial $v$ with mean arbitrarily close, first truncating from below. The multiplier $\exp(-2\sum_{k>0}\widehat v(k)z^k)$ has the required constant coefficient and modulus $\exp(\widehat v(0)-v)$.

Put $q=hA$, so $q_0=1$ and $hD=qR$. Unless $R$ is a binomial with both nonzero coefficients of modulus one, we claim
\begin{equation}\label{eq:threebd}
             E(\tau)\ge 1+\tau+\frac{2\tau+\tau^2}{1+3\tau+\tau^2}
                     =\frac{1+6\tau+5\tau^2+\tau^3}{1+3\tau+\tau^2}.
\end{equation}
When $D(0)\ge2$ the constant terms suffice. For $D(0)=1$, write $R=1+c z^a+\cdots$ with $a>0$ the next index. Minimizing $|q_a|^2+\tau|q_a+c|^2$ gives $\tau|c|^2/(1+\tau)$, which suffices if $|c|\ge2$. Otherwise there is a third term $e z^b$ with $b>a$ and $|e|\ge1$. If $b\ne2a$, the coefficients $q_b,q_{b-a}$ are distinct from $q_0,q_a$. Their squared moduli together with $\tau|q_b+c q_{b-a}+e|^2$ contribute at least $\tau/(1+2\tau)$. Together with $\tau/(1+\tau)$ this proves \eqref{eq:threebd}. If $b=2a$, minimizing first in $q_b$ leaves
\[
                 |q_a|^2+\tau|q_a+c|^2+
                           \frac{\tau}{1+\tau}|c q_a+e|^2 .
\]
The minimum is
\[
              \frac{\tau}{1+\tau}+
              \frac{\tau(1+\tau)}{1+3\tau+\tau^2}
                         \left|e-\frac{\tau}{1+\tau}\right|^2 .
\]
It is smallest for $e=1$ and then gives exactly the fraction in \eqref{eq:threebd}.

Average $\tfrac12\log E(\tau)$ for $\tau=1/(16\sin^2\theta)$ with $\theta$ uniform on $[0,\pi/2]$. The identity
\[
                \tfrac12\operatorname{avg}_{\theta}\log(1+a\tau)
                      =\ars(\sqrt a/4)\qquad(a>0)
\]
follows by factoring the quadratic expression in $e^{2i\theta}$ or differentiating. The average is precisely the left side of \eqref{eq:three}. The rational function in \eqref{eq:threebd} gives a lower bound exceeding $0.325$ by the calculation in Section~\ref{se:bounds}. This proves the one-variable claim.

In several variables take substitutions $Y=(z,z^n,\ldots,z^{n^{s-1}})$ with $n\to\infty$. They separate any fixed finite set of exponents eventually and the least coefficient of $A$ is a vertex coefficient. The same integral converges: for fixed $\tau$ apply Boyd--Lawton to $AA^*+\tau DD^*$. Its average log is bounded below by $2m(A_{\rm sub})\ge0$ and above by $\log(\|A\|_1^2+\tau\|D\|_1^2)$ with coefficient lengths here. This is an integrable majorant in $\theta$. Thus every sufficiently late ratio is a signed binomial. The two exponents must be the differences of the respective least and greatest exponents of $D,A$. These come from fixed vectors after a subsequence, as do their signs. The identity after clearing $A$ lifts by separation of finite supports. This proves the lemma.
\end{proof}

Apply the lemma to $D=F_j-G_j$. There are signed monomials $b_1,b_2$ in $Y$ with distinct exponents such that
\begin{equation}\label{eq:bin}
             d=b_1+b_2=b_1(1+X),\qquad X=b_2/b_1 .
\end{equation}
The variable $X$ is uniform on the circle. Write
\[
 \begin{gathered}
       p=|d|/4=\sinh x,\qquad c_x=\cosh x,\qquad 0\le p\le1/2,\\
       s=\sinh m,\qquad c=\cosh m .
 \end{gathered}
\]
We will use the small remaining amount
\begin{equation}\label{eq:slack}
            m(A)+\Delta<0.013,\qquad
            \Delta=\int u,\qquad \int x>0.31017 .
\end{equation}
This follows from \eqref{eq:cost}, $\cm<0.323067$ and Section~\ref{se:bounds}.

\section{Clearing intermediate coefficients}
Write
\[
                  \phi=\frac{f-1}{M-f/M},\qquad
                  \psi=\frac{g-1}{M-g/M}.
\]
They vanish at zero and have sup norm at most one. These definitions apply almost everywhere since $m>0$ when $d\ne0$. The identity
\[
       f/g-1=\frac{2s(\phi-\psi)}{(1+\phi/M)(1+M\psi)}
\]
shows that $\phi-\psi$ starts at $j$. Set
\[
       U=(\phi-\psi)/(2t^j),\quad V=(\phi+\psi)/2,\quad
       a=|U_0|=p/s,\qquad \delta=\sqrt{1-a^2}.
\]
Then $\|U\|_\infty\le1$ and $\|U\|_2^2+\|V\|_2^2\le1$ by the parallelogram identity, so $\|V\|_2\le\delta$.

\begin{lemma}\label{le:inter}
All coefficients of $f/g$ at $j+1,\ldots,2j-1$ vanish identically as rational functions of $Y$.
\end{lemma}
\begin{proof}
Suppose $E$ is the first nonzero coefficient there, at $j+k$, $1\le k<j$. Then
\[
                  A E=F_{j+k}-G_{j+k}-d G_k
\]
is a nonzero integral Laurent polynomial. Comparing coefficients at $k$ after dividing the displayed identity above by $t^j$ gives
\[
                  U_k=E/(4s)+U_0\{2cV_k+(V^2)_k\}.
\]
We have $|U_k|\le\delta^2$ by \eqref{eq:Wiener}. Also
\[
      |2c V_k+(V^2)_k|\le 2c|V_k|+\delta^2-|V_k|^2\le 2c\delta ,
\]
since $V_0=0$. Using $s-p\le u c$ we obtain
\begin{align*}
     |E|&\le4s(\delta^2+2ca\delta)
           \le 8 c\sqrt u(\sqrt u+\sqrt{2p c}).
\end{align*}
Indeed $s\delta^2\le2(s-p)$ and $p^2\delta^2\le2p(s-p)$. Since $c\le e^u c_x$, $\int c_x\le1+\frac12\int p^2=17/16$ and $\int p=1/\pi$, Jensen's inequality and Cauchy--Schwarz imply
\[
 \begin{split}
 e^{-m(A)}\ \le\ \exp\int\log|E|
 &\le 8\sqrt\Delta\,e^{3\Delta/2}\frac{17}{16}
       \left(\sqrt\Delta+\sqrt{\frac{2\sqrt{5/4}}{\pi}}\right)\\
 &<0.96<e^{-0.013}.
 \end{split}
\]
This contradicts \eqref{eq:slack}.
\end{proof}

\section{The second logarithmic coefficient}
Define $B=[t^{2j}]\log(F/G)$, using the formal logarithm at constant term one. Lemma~\ref{le:inter} gives
\begin{equation}\label{eq:integralB}
      A(B+d^2/2)=F_{2j}-G_{2j}-d G_j\in\Z[Y^{\pm1}].
\end{equation}
The following sharp bound will be used once to identify $B$ and again to get the exact measure.

\begin{lemma}\label{le:sharp}
At almost every $Y$ we have
\begin{equation}\label{eq:sharp}
        |B|\le
        \begin{cases}
            8 c p\delta,&ca\ge\delta,\\
            4s(1+p^2),&ca<\delta .
        \end{cases}
\end{equation}
Moreover
\begin{equation}\label{eq:soft}
        |B|^2e^{-3u}\le 128u\big(p c_x^3+1/54\big).
\end{equation}
\end{lemma}

\begin{proof}
Keep only the coefficients of $f,g$ at multiples of $j$, using $z=t^j$ as variable, and call the two resulting functions $f^\circ,g^\circ$. They are averages of rotations, so their sup norms remain at most $M$. The quotient $f^\circ/g^\circ$ has first two logarithmic coefficients $d,B$ because of Lemma~\ref{le:inter}. This step is why the intermediate coefficients were removed.

Form the two disk maps $\phi^\circ,\psi^\circ$ from $f^\circ,g^\circ$ by the same fractional linear formula as before. Write their first coefficients as $v+w,v-w$ respectively. Expanding
\[
           \log f^\circ=\log(1+M\phi^\circ)-\log(1+\phi^\circ/M)
\]
and the analogous expression for $g^\circ$, we find
\[
                   d=4s w,\qquad
                   B=2s\big(\phi^\circ_2-\psi^\circ_2-4c v w\big).
\]
In particular $|w|=a$, $|v|\le\delta$. Schwarz--Pick applied after division by $z$ bounds the sum of the two second coefficient moduli by $2(1-|v|^2-a^2)$. Thus
\[
                   |B|\le4s(\delta^2-|v|^2+2ca|v|).
\]
The maximum on $0\le |v|\le\delta$ gives \eqref{eq:sharp}.

In the first case $p^2\delta^2\le2p u c$ and $c\le e^u c_x$ imply \eqref{eq:soft}. In the second case $s\ge\sqrt2\,p$, so $(\sqrt2-1)p\le u c_x e^u$. Use $s\le p e^u+c_x\sinh u$ and $\sinh u\le e^u u/(1+u)$, the latter from $\tanh u\le u$. This gives
\[
 \frac{|B|^2 e^{-3u}}{128u}
     \le \frac{3+\sqrt2}{8}\,p c_x^5
             +\frac{c_x^6}{8}\frac{u e^{-u}}{(1+u)^2}
     \le 0.7\,p c_x^3+\frac{c_x^6}{54}
     \le p c_x^3+\frac1{54}.
\]
We used $u/(1+u)^3\le4/27$, $c_x^2\le5/4$ and $(1+p^2)^3-1\le2p$ on $[0,1/2]$. The bound for $u=0$ follows directly from the first case.
\end{proof}

\subsection{A discrete coefficient test}
We now show that
\begin{equation}\label{eq:Bposs}
            B=\tfrac12(\epsilon b_1^2+\eta b_2^2),\qquad
                      \epsilon,\eta\in\{1,-1\}.
\end{equation}
The key is to apply \eqref{eq:soft} to a rational function whose constant coefficient is constrained, even though $A$ could have zeros in the disk.

Start with the case of one $Y$ variable, denoted $z$. Order the two monomials so $X=\pm z^k$ with $k>0$. Normalize $A$ by a signed monomial to have constant coefficient one and no negative powers. This does not change \eqref{eq:integralB} or any modulus in the proof. Set
\[
                Q=B/b_1^2,\qquad W=1-X/5 .
\]
In the Laurent expansion at zero, $Q$ has coefficients in $\Z$ except at indices $0$ and $2k$, where they lie in $\Z+\tfrac12$. This follows from \eqref{eq:integralB} since $(1+X)^2/2$ has just these two half-integral coefficients and $1/A$ has integral Taylor coefficients.

Take $v_N=\max\{-N,\log|A|+3u/2\}$. By \eqref{eq:slack} we can choose finite $N$ with $\int v_N<0.0195$. A bounded analytic function $h$ with $h_0=1$ and boundary modulus $\exp(\int v_N-v_N)$ is obtained by exponentiating the analytic function with real part the Poisson extension of $\int v_N-v_N$ and imaginary part zero at the origin. This real part is bounded above since $v_N\ge-N$. With $\beta=hA$ we have
\[
         \beta_0=1,\qquad
         |\beta|^2\le e^{0.039-3u},\qquad
         \|\beta-1\|_2^2<0.04 .
\]
Since $AQ$ is a Laurent polynomial with half-integral coefficients, the boundary function $\beta W Q$ has precisely the Laurent coefficients obtained by formal multiplication. No expansion of $1/A$ on the boundary is required.

From $|1+X|=4p$ we have $|W|^2=36/25-(16/5)p^2$. The elementary bound
\begin{equation}\label{eq:weight}
 \max_{0\le p\le1/2}(p c_x^3+1/54)(36/25-(16/5)p^2)<0.49
\end{equation}
is verified in Section~\ref{se:bounds}. Equations \eqref{eq:soft} and \eqref{eq:slack} therefore give
\begin{equation}\label{eq:energy}
               \|\beta W Q\|_2^2\le e^{0.039}\,128\Delta\cdot0.49<0.85 .
\end{equation}

We check the consequences in the order of the Laurent coefficients.
\begin{enumerate}
\item A nonzero coefficient of negative index is impossible: the first would be an integer of modulus at least one retained by $\beta W$. Thus $Q_0=\pm1/2$, since its modulus is less than one.
\item If the next nonzero coefficient occurs before $2k$, it has modulus at least one. The corresponding coefficient of $\beta W Q$ has modulus at least $1-\frac12(0.2+0.2)=0.8$, using $\|\beta-1\|_2<0.2$ and $W=1-X/5$. Together with the constant term this contributes at least $0.25+0.8^2>0.85$. Thus the next nonzero coefficient is at $2k$ and must be $\pm1/2$ by the same estimate.
\item If a later coefficient occurs, take the first at $l>2k$, and write $Q^{(0)}=Q_0+Q_{2k}z^{2k}$. From indices $1$ through $l$, the coefficients of $W Q$ have Euclidean norm at least $\sqrt{1.06}$. Indeed at $k,2k,l$ their moduli are at least $0.1,0.5,0.9$, respectively. On those indices the difference between $\beta W Q$ and $W Q$ comes entirely from $(\beta-1)W Q^{(0)}$, of norm at most $0.2\cdot 1.2=0.24$ by the coefficient length of $W Q^{(0)}$. Hence the squared norm including the constant term is at least $0.25+(\sqrt{1.06}-0.24)^2>0.87$, again impossible.
\end{enumerate}
In the second step, at an index greater than $k$ the coefficient of $\beta W$ has modulus at most $0.2(1+1/5)$, which is also below $0.4$. This proves \eqref{eq:Bposs} in one variable.

For several $Y$ variables apply the same substitutions as in Lemma~\ref{le:three}, keeping $t$ independent. The ratio coefficients in \eqref{eq:bin}, Lemma~\ref{le:inter} and \eqref{eq:integralB} specialize as identities. The first-layer denominator remains nonzero with unit extreme coefficients and $X$ remains nonconstant for large indices. The full measure $m(F)$ under these substitutions converges to the original value by Boyd--Lawton for monomial substitutions \cite{BGMP}; the maps on exponent lattices have no bounded relations. Thus the strict bound $m(A)+\Delta<0.013$ still holds for every sufficiently late substitution by \eqref{eq:cost}, regardless of the direction of convergence of $m(F)$. The preceding one-variable proof applies. After choosing a subsequence with fixed signs, clear $A$ and use separation of the finite supports to lift \eqref{eq:Bposs}.

\subsection{The signs are opposite}
If the signs in \eqref{eq:Bposs} agree, write $X=e^{2i\theta}$. The pair $(p,|B|)$ has the distribution of $(\tfrac12\sin t,|\cos(2t)|)$ with $t$ uniform on $[0,\pi/2]$. By \eqref{eq:soft} and $e^{3u}\le1/(1-3u)$ for $3u<1$, we get for all $u\ge0$
\[
                    u\ge\frac{|B|^2}{128(p c_x^3+1/54)+3|B|^2}.
\]
This bound depends only on $X$ and is automatically true for $3u\ge1$. On $0\le t\le1/2$ use $p\le t/2$, $c_x^3\le1+8p^2/5$ and $|\cos(2t)|\ge1-2t^2$. With $t_i=i/24$, $v_i=t_i/2$ and $q_i=(1-2t_i^2)^2$ a lower sum gives
\[
     \Delta\ge \frac{7}{11\cdot24}\sum_{i=1}^{12}
     \frac{q_i}{128(v_i(1+8v_i^2/5)+1/54)+3q_i}>0.0138 .
\]
This contradicts \eqref{eq:slack}. Thus $B=\pm(b_1^2-b_2^2)/2$.

\section{Sharp comparison with a trinomial}\label{sec:sharp}
\begin{proof}[Conclusion of the proof of Proposition~\ref{th:min}]
Choose signed monomials $\alpha,\gamma$ in $Y$ so that
\[
          d=\alpha-\gamma,\qquad B=(\gamma^2-\alpha^2)/2.
\]
The two choices $(\alpha,\gamma)=(b_1,-b_2),(b_2,-b_1)$ give the required opposite signs. Compare with
\[
            W_1(z)=1+\alpha z+\alpha\gamma z^2,\qquad
            W_2(z)=1+\gamma z+\alpha\gamma z^2 .
\]
Their boundary moduli agree for fixed $Y$ on the torus. Their quotient has the same first two logarithmic coefficients $d,B$. Let $m_0=\int_{\TT}\log|W_1(z)|\dx(z)$, a function of $Y$.

For $d\ne0$ the polynomial $W_1$ has one root in the open disk and one outside the closed disk. Indeed the product has modulus one and a unit-circle root would be shared by $W_2$, contradicting $W_1-W_2=d z$. Thus the normalized bounded functions obtained from $W_1,W_2$ by the common multiplier of Section~\ref{sec:direction} are each a disk automorphism times $e^{m_0}$, by their single interior zero and constant boundary modulus. In the calculation of Lemma~\ref{le:sharp} the two disk maps are rotations times $z$. It follows that $|v+w|=|v-w|=1$, and the two second coefficients of the disk maps vanish. Consequently
\[
 \begin{aligned}
           |B|&=8p\cosh(m_0)\sqrt{1-p^2/\sinh^2(m_0)},\\
           \sqrt{1-p^2/\sinh^2(m_0)}&=\frac{|\alpha+\gamma|}{4\cosh(m_0)}
           \le\tfrac12 .
 \end{aligned}
\]
In particular we are in the first branch of \eqref{eq:sharp} for all $x\le m\le m_0$ with $m>0$, since $a\ge\sqrt3/2$ there. Its right side is strictly increasing in $m$ for $p>0$. Therefore \eqref{eq:sharp} forces $m\ge m_0$ pointwise almost everywhere.

The two nonconstant monomials of $W_1(t^j)$ have independent exponents since $\alpha/\gamma$ is nonconstant. The pushforward of Haar measure under these two monomials is Haar measure on the two-dimensional torus. Hence
\[
                     m(P)=m(A)+\int m\ \ge\ \int m_0=\cm .
\]
This proves the inequality.
\end{proof}

\section{The least accumulation point}
\begin{proof}[Proof of Theorem~\ref{th:limit}]
Let \(L\in\mathcal S'\) and choose a sequence of distinct elements
\(M(P_i)\in\mathcal S\) tending to \(L\). By
Proposition~\ref{prop:reduction}, \(L=M(U)\) for an integral Laurent
polynomial \(U\) coprime to \(U^*\) with \(\nrank U\ge2\).
Proposition~\ref{th:min} gives \(L\ge\Rho\).

For attainment take \(T_n=1+z+z^n\) with \(n=6k\), \(k\ge1\).
A common root \(\xi\) of \(T_n\) and \(T_n^{\mathrm{rev}}\) would
satisfy \(\xi\ne0\) and \(\xi^{n-2}=1\) by subtraction. Thus
\(\xi^2+\xi+1=0\), which requires \(3\mid n-2\), impossible for
this subsequence. Each nonunit factor has nonzero constant term
and positive degree, since \(T_n\) is monic with constant term one.
A reciprocal factor would divide both \(T_n\) and \(T_n^{\mathrm{rev}}\).

Let \(\theta_0=1.324717\ldots\) be the real root of \(x^3-x-1\).
Smyth's lower bound gives measure at least \(\theta_0\) for each
nonreciprocal irreducible factor \cite{Smyth}. On the other hand,
Jensen and Parseval give
\[
  M(T_n)^2\le\int_{\TT}|T_n(z)|^2\dx(z)=3<\theta_0^4.
\]
Consequently \(T_n\) is irreducible and its measure belongs to
\(\mathcal S\). The asymptotic formula of Boyd and Duke
\cite[Appendix 2]{Boyd}\cite[Theorem 6]{Duke} gives, on this subsequence,
\[
  m(T_n)=\cm+\frac{\sqrt3\,\pi}{18n^2}+O(n^{-3}).
\]
The measures tend to \(\Rho\) and are strictly above it for all
sufficiently large \(k\). This proves \(\Rho\in\mathcal S'\).
\end{proof}

\appendix
\section{Numerical inequalities}\label{se:bounds}
The finite inequalities below can be reproduced with
\nolinkurl{scripts/verify_first_limit.py} using rational arithmetic.
The checks use alternating series and rational interval bounds.

\begin{enumerate}
\item Integrating the Fourier series of $\log(2\cos(t/2))$ on $0\le t\le2\pi/3$ gives
\[
              \cm=\frac{\sqrt3}{2\pi}\sum_{k\ge1}\frac{a_k}{k^2},
 \qquad (a_1,\ldots,a_6)=(1,1,0,-1,-1,0)
\]
with period six. After $6000$ terms the error in the sum is at most $2/6001^2$ by partial summation. This gives $0.323065<\cm<0.323067$. Also the series of $\ars$ and the integrals of odd powers of the sine yield
\[
          \int x=\frac2\pi\sum_{n\ge0}
                   \frac{(-1)^n 2^{-2n-1}}{(2n+1)^2}>0.31017
\]
by ten terms. The script uses Machin's identity for $\pi$.
\item For \eqref{eq:threebd} the averaged lower bound is
\[
         \sum_{\lambda_i}\ars(\sqrt{\lambda_i}/4)-
           \sum_{\nu_i}\ars(\sqrt{\nu_i}/4),
\]
where $\lambda_i$ are the roots of $y^3-6y^2+5y-1$, and $\nu_i$ those of $y^2-3y+1$. By sign changes the former lie just above $0.30797,0.64310,5.04891$, the latter just below $0.38197,2.61804$, in intervals of width $10^{-5}$. Eight terms of the alternating series for $\ars$ in the first sum and seven in the second give a lower bound $>0.32508$.
\item For \eqref{eq:weight} use $(1+p^2)^{3/2}\le1+8p^2/5$, by convexity in $p^2$ and the endpoint values. On $i/2000\le p\le(i+1)/2000$ for $0\le i<1000$ evaluate the increasing factor at the right endpoint and the decreasing one at the left endpoint. The maximum of the rational bounds is below $0.48922$. The same certificate checks the inequalities $\exp(4h)-\exp(2h)<\exp(0.56)$ and $4\exp(2h)(h-0.28)<1$ at $h=0.323067$. It also checks the geometric-mean bound in Lemma~\ref{le:inter} and the lower sum used to distinguish the signs in \eqref{eq:Bposs}.
\end{enumerate}

\section*{Formal verification}
The companion Lean~4 formalization (102 modules, Lean~4.37.0 and Mathlib~v4.37.0)
gives a complete, unconditional proof of Theorem~\ref{th:limit}, including the
sparse-quotient theorem, the bounded-relations instance needed for monomial
substitutions in every finite dimension, the multivariate lower bound, and
attainment by the trinomial sequence. All project declarations depend only on
Lean's three standard axioms (\texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}), and the exported theorem bodies and transitive dependencies
pass \texttt{leanchecker}, \texttt{leanchecker-paranoid}, and \texttt{lean4lean}.
The full source code and verification logs are available at
\url{https://github.com/Zzi-Wang/boyd-mahler-measure-limit-lean4} (archived at \url{https://doi.org/10.5281/zenodo.25482763}).

\section*{AI USE DECLARATION}
OpenAI Codex contributed to the development and drafting of the
sparse-quotient argument, the specialization reduction, and the
Schwarz--Pick comparison in Sections~\ref{sec:sparse}--\ref{sec:sharp}.
It also contributed to the Lean development and to the preparation of
this manuscript from research drafts 23, 26 and 27.

\bibliographystyle{aomplain}
\bibliography{boyd_references}
\end{document}